\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Sharp Dirichlet energy bounds for two-point oscillations of Lipschitz functions on nested balls},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bB}{\overline{B}}
\newcommand{\pr}[1]{\href{https://github.com/lefttosolve2/open-math-agents/pull/#1}{\##1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Sharp Dirichlet energy bounds for two-point oscillations\\[4pt]
of Lipschitz functions on nested balls\par}
\vspace{10pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small 21 December 2026}
\end{center}

\begin{abstract}
For a $1$-Lipschitz function on a three-dimensional ball, we
minimize Dirichlet energy at a prescribed difference $s$ on a
smaller concentric ball. For every feasible $s>0$ we give a limit
of finite convex programs with explicit error bounds. The companion
plate theorem identifies the minimizing pairs as the endpoints
of diameters of the inner ball.
For small $s$ the optimized Neumann estimate of $s^3$ divided by
the minimum energy is sharp through cubic order. We compute its
first loss at fourth order in terms of the background field at
the antipodes. An application gives $C_{\rm LO}<1.450792758613765506$
for all fixed particle numbers. Lean~4 proofs cover the expansion,
the finite programs, the classification of minimizers and the application.
An alternative proof of the antipodal comparison uses axial stress.
\end{abstract}

\sect{The two-point problem}
Write $B_r=\{x\in\R^3:|x|<r\}$ and $\bB_r=\{x\in\R^3:|x|\le r\}$.
Fix $0<b<B$. Normalize volume by $\dd\nu=3\dd x/(4\pi)$ and set
\[
 \E(f)=\int_{B_B}|\nabla f|^2\dd\nu,\qquad
 \theta=\frac{b^2}{B^2},\qquad
 Q=\frac{2}{B}\left(\frac{2\theta}{1-\theta^2}
              +\log\frac{1+\theta}{1-\theta}\right)-\frac1b .
\]
For a prescribed gap $s>0$, let
\[
 \mathcal F_{b,B}(s)=\sup\left\{
 \frac{s^3}{\E(f)}\,\middle|\,
 \begin{array}{l}
 f\colon\bB_B\to\R,\quad \Lip(f)\le1,\\
 v,w\in\bB_b,\quad f(v)-f(w)=s
 \end{array}\right\}
\]
whenever the class is nonempty. The pair need not realize the full
oscillation. Dividing an $L$-Lipschitz function by $L>0$ puts its
gap $D$ in this normalization with $s=D/L$. With $B$ fixed write
\[
 a=\frac14 Q'(b)=\frac1{4b^2}+\frac{4b}{B^3(1-\theta^2)^2}>0.
\]

\begin{theorem}\label{thm}
Suppose $\Lip(f)\le L$, $L>0$, $v,w\in\bB_b$ and
$0<D=f(v)-f(w)<4L(B-b)$. Then
\begin{equation}\label{affine}
 D^3\le \left(8L+\frac34 QD\right)\E(f).
\end{equation}
If a uniform bound of this form holds with coefficient $AL+KD$,
then $A\ge8$, and $A=8$ implies $K\ge3Q/4$. For all sufficiently
small $s>0$ the class above is nonempty and
\begin{equation}\label{expansion}
 \begin{aligned}
 \mathcal F_{b,B}(s)={}&8+\frac34Qs-\frac{3}{128}Q^2s^2
       +\frac{11}{4096}Q^3s^3\\
 &-\left(\frac{51}{131072}Q^4+\frac{3}{128}a^2\right)s^4
   +o(s^4)\qquad(s\downarrow0).
 \end{aligned}
\end{equation}
\end{theorem}

The prescribed pair may realize the oscillation on $\bB_b$.
The expansion holds for both signs of $Q$ and for $Q=0$.
For all $0<s\le 2b$ the supremum is attained. See Theorem~\ref{finiteopt}
for the error bounds and Corollary~\ref{pinned} for a single convex program
at each scale.

\newpage
\linespread{1.015}\selectfont
\subsection*{The whole-space constant and the boundary correction}
The cubic scaling follows from gradient interpolation
\cite[Theorem 2.7, $p=2$, $q=\infty$]{MP}. The sharp leading constant
has a more specific precedent. Bonheure, Colasuonno and F\"oldes
\cite[Lemmas 3.6 and 3.8]{BCF} show that on $\R^3$, for
$u\in D^{1,2}(\R^3)$ with Lipschitz bound one,
\[
 \int_{\R^3}|\nabla u|^2\dd x\ \ge\ \frac{2\pi}{3}\|u\|_\infty^3 .
\]
Their unit-height extremizer is $1-r$ for $r\le1/2$ and $1/(4r)$
outside. Hence with $\E_\infty$ defined using $\nu$ on all of $\R^3$,
rescaling the function gives $\|u\|_\infty^3\le2L\E_\infty(u)$.
Apply this to the positive and negative parts. If $p$ and $c$ are
their suprema, their energies add and
\[
 (\operatorname{osc}u)^3=(p+c)^3
 \le4(p^3+c^3)\le8L\E_\infty(u).
\]
The constant is sharp. Truncate the positive profile by subtracting
$\epsilon$ and taking the positive part. Two translates with disjoint
supports, taken with opposite signs, have Lipschitz bound one,
oscillation $2(1-\epsilon)$ and total normalized energy tending to one.
This derives the whole-space two-point constant from the one-point result.

\paragraph{The first correction.}
In the ball, the two charges interact with each other and with the
boundary. Afanaseva-Grigoreva and Prilepkina
\cite[Theorem~2 and (4)--(5)]{PA} study the regularized Neumann energy
of alternating charges on prescribed circles. For two opposite unit
charges on one centered circle their maximizing configuration is
antipodal. Multiplying their kernel in the unit ball by $4\pi$,
taking the regular diagonal and opposite values at radius $\sqrt\theta$,
and subtracting gives $BQ/2$. Section~3 bounds the energy for
arbitrary pairs throughout the closed inner ball.

Regular terms in Dirichlet integrals also occur in the reduced
moduli of degenerating condensers \cite{Dub,AGP}. Gulyaeva and
Prilepkina \cite{GP} relate simultaneous plate degeneration to discrete
Neumann energy. For two neutralizing unit charges at our antipodes,
the finite part is $Q/(4\pi)$ in the normalization of Gulyaeva,
Kalmykov and Prilepkina \cite[Lemma~2.1 and the formula following
Corollary~2.7]{GKP}.
Here the Lipschitz constraint holds throughout both cores.
At fourth order we need the gradient of the smooth field there.
The use of a local dipole has a parallel in small-inclusion
expansions for conductivity \cite[Theorem~1.1]{AK}. That result
expands boundary voltages. Our task in Section~4 is to prove that
the dipole energy is forced by a prescribed gap and a common
Lipschitz bound.

\paragraph{Application.}
In the Lieb--Oxford problem \cite{LO}, P\'alsson \cite{Palsson} lowered
Ye Li's bound $1.5342$ \cite{YeLi} below the ion-sphere value. His
Lemma S13 controls oscillation by translating averages.
Our earlier proposal \cite{original} compares the endpoints in one
ball using a neutral pair and discards their mutual interaction.
Section~\ref{application} uses only \eqref{affine} to quantify the effect of retaining
this interaction and the exact boundary correction. Appendix~\ref{screen} passes to general laws.
The numerical improvement from this correction alone is between
$1.138$ and $1.898$ times $10^{-14}$. Yong Li's argument \cite{Li}
and its refinement \cite{LiLean} give smaller global coefficients.
The software for \cite[Section~10]{LiLean} already includes versions of
74 modules from our Neumann development, covering the affine inequality
and the global bound. The fourth-order expansion and the finite-gap
results are separate from that release.

\newpage
\linespread{0.985}\selectfont
\sect{A neutral source and its boundary condition}
The form of \eqref{affine} separates two effects. Smearing a charge
at each endpoint costs energy of order $1/h$ at scale $h$, even in
the absence of a boundary. The regular part of the potential and the
interaction between fixed distinct centers contribute at order one. To test
whether a uniform bound can improve either coefficient, we use the
potentials themselves as a family of Lipschitz functions.

Let $|c|\le b$ and $0<h<B-b$. Around $c$ place a probability
measure $\mu_c$ with uniform angular law and radial mass
$2s\dd s/h^2$ for $0<s<h$. Its mean distance from $c$ is $2h/3$.
The potential of this measure at distance $r$ from $c$ is
\begin{equation}\label{phi}
 P_h(r)=\int_0^h\frac{2s}{h^2\max(s,r)}\dd s
   =\begin{cases}(2h-r)/h^2,&0\le r\le h,\\
                  1/r,&r\ge h .
     \end{cases}
\end{equation}
Indeed, the spherical mean of the Newton kernel is
\[
  \frac12\int_{-1}^1\frac{\dd u}{\sqrt{r^2+s^2-2rsu}}
       =\frac{1}{\max(r,s)}\qquad (r+s>0).
\]
This follows by elementary integration, including the integrable
endpoint at $r=s>0$. Integrating \eqref{phi} against the same radial
law gives self-interaction $4/(3h)$, without a factor of $1/2$.

For $0\le s\le1$ introduce
\begin{align}
 F_{sc}(x)&=\left(1-\frac{2s\,x\cdot c}{B^2}
             +\frac{s^2|x|^2|c|^2}{B^4}\right)^{-1/2},\notag\\
 H_c(x)&=\frac1B\left(F_c(x)-1+
           \int_0^1\frac{F_{sc}(x)-1}{s}\dd s\right).\label{H}
\end{align}
This is the regular correction in the classical Neumann kernel of a
ball, up to a constant and normalization \cite[p.~102, (2.1)--(2.2)]{STT}.
For $sc\ne0$ the pole $B^2c/(s|c|^2)$ lies outside the closed ball.
For $sc=0$ the profile is constant. The quotient in \eqref{H}
extends smoothly across $s=0$ on a neighborhood of $\bB_B$ by
Taylor expansion in $s$. Hence $H_c$ is harmonic there.

\begin{lemma}\label{green}
For $|v|,|w|\le b$ set $\sigma=\mu_v-\mu_w$ and
$U=P_h(|\cdot-v|)-P_h(|\cdot-w|)+H_v-H_w$.
Then $\partial_n U=0$ on $\partial B_B$, and for Lipschitz $\varphi$
on the closed ball,
\begin{equation}\label{weak}
  \int_{B_B}\nabla U\cdot\nabla\varphi\dd\nu
   =3\int\varphi\dd\sigma .
\end{equation}
\end{lemma}
\begin{proof}
On a unit ray $\omega$, write $a(s)=F_{sc}(B\omega)$.
Near $r=B$ the Newton term is $a(B/r)/r$, with derivative
$-(a(1)+a'(1))/B^2$ at $B$. In \eqref{H} the first term contributes
$a'(1)/B^2$ and the integral, written as
$B^{-1}\int_0^{r/B}(a(t)-1)\dd t/t$, contributes $(a(1)-1)/B^2$. The residual $-1/B^2$ cancels
between the two centers.

Write $W=\varphi\nabla U$. Off the centers and core spheres,
$-\Delta U$ equals $4\pi$ times the density of $\sigma$ by \eqref{phi},
since $\dd\mu_c/\dd x=1/(2\pi h^2|x-c|)$ inside the core. Thus
\eqref{weak} follows from $\int_{B_B}\operatorname{div}W\dd x=0$.

Give the field arbitrary bounded values at the centers. It is bounded
and, for almost every $x$ and every $y$ in the closed ball,
$|W(x)-W(y)|\le g(x)|x-y|$ with
$g(x)=C(1+|x-v|^{-1}+|x-w|^{-1})\in L^1(B_B)$.
Indeed the radial slopes match at $h$ and the unit radial vector
changes by at most $2|x-y|/|x-c|$. Cut off $W$ by
$\chi_t=\min(1,(B^2-|x|^2)/t)$ inside and extend by zero.
Each coordinate difference quotient integrates to zero by translation.
For increments below one it is dominated on $B_{B+1}$ by
$g\mathbf1_{B_B}+C_t$, using the cutoff at the boundary.
Differentiability almost everywhere and dominated convergence give
$\int\operatorname{div}(\chi_t W)=0$. Tangency at the point on
the same boundary ray gives $|x\cdot W(x)|\le(B^2-|x|^2)g(x)$.
Hence $|\nabla\chi_t\cdot W|\le2g$ and this term tends to zero
almost everywhere as $t\downarrow0$. Dominated convergence finishes.
\end{proof}

\newpage
\linespread{1.075}\selectfont
\sect{Maximizing the energy and testing the gap}
The correction can be computed at the centers. Define
\[
 T(v,w)=H_v(v)-H_v(w)-H_w(v)+H_w(w),\qquad
 k(t)=\frac{1}{B}\left(\frac{t}{1-t}-\log(1-t)\right).
\]
\begin{proposition}\label{max}
Suppose $|v|,|w|\le b$, $0<h<B-b$ and $d=|v-w|\ge2h$. Then
\begin{equation}\label{pair}
 \frac{\E(U)}{3}=\frac{8}{3h}-\frac{2}{d}+T(v,w)
                 \le \frac{8}{3h}+Q .
\end{equation}
For $h\le b$, equality in the inequality holds when $w=-v$ and
$|v|=b$.
\end{proposition}
\begin{proof}
Test \eqref{weak} with $U$. The two self-interactions contribute
$8/(3h)$. On the support of each spread charge the potential of the
other is the point potential. Its mean is $1/d$ by \eqref{phi} or
the mean-value property. Applying the same property to $H_v,H_w$
gives the identity in \eqref{pair}.

If $|x|,|c|\le b$, the triangle inequality for the exterior pole gives
\[
 \frac1{1+s\theta}\le F_{sc}(x)\le\frac1{1-s\theta}.
\]
Subtract $1$, divide by $s>0$, and integrate. Inserting also the
bounds at $s=1$ in \eqref{H} gives
$k(-\theta)\le H_c(x)\le k(\theta)$.
Consequently $T(v,w)\le 2(k(\theta)-k(-\theta))$. This last
quantity is $Q+1/b$. Since $d\le2b$, the mutual term is at most
$-1/b$. For antipodal centers of norm $b$ all four profile bounds
are attained with the required signs, and $d=2b$.
\end{proof}

\begin{proof}[Proof of the inequality in Theorem~\ref{thm}]
Take $h=D/(4L)$. The hypotheses give $h<B-b$ and $4h\le d=|v-w|$.
The mean radius and Lipschitz bound give
\[
 \int f\dd\sigma\ \ge\ D-\frac{4Lh}{3}=\frac{2D}{3}.
\]
Using \eqref{weak} and Cauchy--Schwarz now gives
\[
  4D^2\le\left(\int_{B_B}\nabla U\cdot\nabla f\dd\nu\right)^2
       \le \E(U)\E(f)\le\left(\frac8h+3Q\right)\E(f).
\]
Multiplication by $D/4$ gives \eqref{affine}.
\end{proof}

\paragraph{Comparison with the earlier correction.}
The estimate in \cite{original} used
$k_0=4\theta((1-\theta)^{-1}+1)/B$. The inequalities
$-\log(1-\theta)\le\theta/(1-\theta)$ and
$\log(1+\theta)\le\theta$ imply $Q+1/b<k_0$.
The extra subtraction of $1/b$ in $Q$ comes entirely from
the mutual interaction.

\paragraph{Why the radial law is useful.}
The scaled potential $h^2P_h$ has slope $-1$ throughout its core.
Thus the Lipschitz error in testing a single charge is attained there.
For fixed distinct centers the other charge and the regular correction
change this slope by only $O(h^2)$ near each core. This explains the
choice of the comparison family in the next section.

\newpage
\sect{Optimal affine coefficients and a choice of scale}
\begin{proof}[Proof of affine optimality in Theorem~\ref{thm}]
Fix $|v|=b$, $w=-v$ and use a free charge radius $\varepsilon$ tending
to zero. Let $U_\varepsilon$ be the potential in Lemma~\ref{green}
and put $f_\varepsilon=\varepsilon^2 U_\varepsilon$. By \eqref{phi}
and the equality case of Proposition~\ref{max},
\begin{align}
 D_\varepsilon&= f_\varepsilon(v)-f_\varepsilon(-v)
                   =4\varepsilon+Q\varepsilon^2,\label{test}\\
 \E(f_\varepsilon)&=8\varepsilon^3+3Q\varepsilon^4.\notag
\end{align}
For the first equality, each core contributes $2\varepsilon$ at
its own center, the two opposite evaluations subtract
$\varepsilon^2/b$, and the four regular evaluations add
$\varepsilon^2(Q+1/b)$.

A Lipschitz bound is $L_\varepsilon=1+M\varepsilon^2$, where one can take
\[
 M=4/b^2+4b/[B(B-b)^2].
\]
Indeed, at any point at least one center is at distance $\ge b$.
For $0<\varepsilon\le b/4$ the corresponding scaled Newton term has
slope at most $\varepsilon^2/b^2$, and the other has slope at most one.
Integrating along segments gives the bound for the Newton terms.
For the regular part, the exterior-pole formula gives
$|\nabla F_{sc}|\le s b/(B-b)^2$ on $\bB_B$ for $|c|\le b$.
Equation \eqref{H} therefore bounds each $|\nabla H_c|$ by
$2b/[B(B-b)^2]$.

For small positive $\varepsilon$, the gap is positive and
$D_\varepsilon/(4L_\varepsilon)<B-b$. In the proposed inequality with
constants $A,K$, divide by $\varepsilon^3$ and let $\varepsilon\to0$.
This gives $64\le8A$. If $A=8$, cancel the leading terms, divide by
$\varepsilon^4$ and pass to the limit. The result is
$48Q\le24Q+32K$, as claimed.
\end{proof}

\begin{corollary}\label{opt}
Under the assumptions of Theorem~\ref{thm}, let
$z=2/(1+\sqrt{1+QD/(4L)})$. Then
\[
 D^3\le \frac{16L}{z^2(3-z)}\,\E(f).
\]
The coefficient is strictly smaller than in \eqref{affine} when $Q\ne0$.
\end{corollary}
\begin{proof}
For $0<t<2$ take $h=tD/(4L)$ when $h<B-b$. Then $2h<d=|v-w|$,
and $3\int f\dd\sigma\ge(3-t)D$. The test in Section~3 gives $D^3\le C(t)\E(f)$ with
$C(t)=(32L/t+3QD)/(3-t)^2$. We have $0<z\le6/5$.
In fact $QD/(4L)\ge-1/2$, so the square root is at least $2/3$.
For $Q\ge0$, $z\le1$ and the original support condition suffices. For $Q<0$, the inequalities
$2\theta/(1-\theta^2)\ge2\theta$ and $-\log(1-\theta)\ge\theta$
give $6b^2/B^3<1/b$, hence $b<3B/5$.
Thus $zD/(4L)\le3b/5<B-b$ in this case as well.
Using $QDz^2=16L(1-z)$ gives $C(z)=16L/[z^2(3-z)]$ and
\[
 C(t)-C(z)=
 \frac{16L(t-z)^2(6-t-2z)}{t z^2(3-t)^2(3-z)} .
\]
Taking $t=1$ gives the strict comparison. The improvement concerns
finite gaps and is consistent with the two sharp affine coefficients.
\end{proof}

\newpage
\linespread{1.085}\selectfont
\subsection*{Energy beyond the optimized comparison}

For small $s>0$ choose the small positive root $h$ of $s=4h+Qh^2$.
It exists by continuity on $[0,s]$ and $h/s\to1/4$. We may take
$2+Qh>0$, $h<B-b$ and $s<4(B-b)$. Every admissible pair satisfies
$d=|v-w|\ge s>2h$. Write
\[
 E_0=8h^3+3Qh^4,\qquad q=T(v,w)-2/d,\qquad V_h=h^2U .
\]
Since $\sqrt{1+Qs/4}=1+Qh/2$, Corollary~\ref{opt} at $L=1$ uses
$z=4/(4+Qh)$ and gives $\E(f)\ge E_0$. We will prove
\begin{equation}\label{mincost}
 \inf_{f,v,w}\E(f)=E_0+6a^2h^7+o(h^7)
\end{equation}
over the same class as in Theorem~\ref{thm}. At the antipodes the background gradient has size $ah^2$.
Canceling this slope in a region of volume of order $h^3$ costs
energy of order $h^7$. The exterior part of the correction also
contributes at that order.

\paragraph{An exact identity.}
Let $\epsilon_v=1$, $\epsilon_w=-1$, and for either center $c$ put
\[
 \ell_c(y)=\epsilon_c[f(c+y)-f(c)]+|y|\ge0,\qquad
 S_c=\int\ell_c(x-c)\dd\mu_c(x).
\]
The mean radius gives $\int f\dd\sigma=s-4h/3+S_v+S_w$.
By \eqref{weak} and \eqref{pair},
\[
 \int_{B_B}\nabla V_h\cdot\nabla f\dd\nu=E_0+3h^2(S_v+S_w),
 \qquad \E(V_h)=8h^3+3qh^4 .
\]
Expanding $\E(f-V_h)$ gives
\begin{equation}\label{calibration}
 \E(f)=E_0+3h^4(Q-q)+6h^2(S_v+S_w)+\E(f-V_h).
\end{equation}
Each of the three terms after $E_0$ is nonnegative. In particular,
\begin{equation}\label{drift}
 Q-q\ge 2/d-1/b\ge (2b-d)/(2b^2).
\end{equation}

\paragraph{The background slope.}
For $d\ge b$, fix $0<\lambda<\min(b/2,B-b)$. With $c'$ the other
center, define near $c$
\[
 J_c(x)=H_c(x)-H_{c'}(x)-|x-c'|^{-1},\qquad A_c=\nabla J_c(c).
\]
On $|x-c|\le\lambda$ and for $h<\lambda$,
$\epsilon_c V_h(x)=h^2[P_h(|x-c|)+J_c(x)]$. The gradients $\nabla J_c(x)$
are jointly continuous in $x,c,c'$ and hence uniformly continuous on
this compact set.
At antipodes of norm $b$ we have $|A_c|=a$. Indeed,
$K(x,y)=H_y(x)-H_{-y}(x)-|x+y|^{-1}$ is symmetric by \eqref{H},
and $2K(x,x)=Q(|x|)$, with $B$ fixed. Differentiation gives
$4A_c=Q'(b)c/b$. Differentiating the formula on page one yields $Q'(b)=4a$.

\newpage
\subsection*{An admissible trial with the sharp cost}

Fix antipodes $v,-v$ of norm $b$. In \eqref{calibration} the pair
loss vanishes. To make both $S_c$ vanish, we cancel the variation
of $J_c$ inside the core. To leading order the correction on a core is linear.
The harmonic extension of linear data on a sphere to a concentric
annulus with zero outer data has radial factor $D_1+D_2t^{-3}$.
This suggests the following cutoff.

Fix $1<r<R$. For $Rh<\lambda$ set
\[
 k(t)=\frac{(\max(r,t)^{-3}-R^{-3})_+}{r^{-3}-R^{-3}},
 \qquad
 e_c(x)=h^2 k(|x-c|/h)\,[J_c(c)-J_c(x)] .
\]
Here $e_c$ is zero outside $B_{Rh}(c)$. These two supports are disjoint.
Put $g=V_h+e_v-e_{-v}$. The center values are unchanged, so
$g(v)-g(-v)=s$ by \eqref{test}. On $|x-c|\le rh$ we have
\[
 \epsilon_c g(x)=h^2 P_h(|x-c|)+h^2 J_c(c).
\]
This restriction is $1$-Lipschitz by \eqref{phi}, and is exactly
conical on $|x-c|\le h$. Outside the two radius-$rh$ balls the
nearer scaled Newton potential has gradient bounded by $r^{-2}$.
The farther center has distance at least $b$. All other gradients,
including those of $e_c$, are $O_{r,R,b,B}(h^2)$ there, since
$|J_c(x)-J_c(c)|=O(Rh)$ on the support and the cutoff has slope
$O_{r,R}(1/h)$. Thus the total slope is at most one for small $h$.
Splitting segments at sphere crossings proves the global Lipschitz
bound. Equation~\eqref{calibration} now gives
\[
 \E(g)=E_0+\E(e_v)+\E(e_{-v}).
\]

\paragraph{Energy of the linear correction.}
On the fixed ball $|y|\le R$, the functions
$h^{-3}e_c(c+hy)$ converge to $-k(|y|) A_c\cdot y$ with gradients
converging uniformly off the two joining spheres. This follows by
applying the first-order Taylor estimate and its gradient bound
before multiplication by $k$. Indeed, the gradient of
$h^{-1}[J_c(c+hy)-J_c(c)]-A_c\cdot y$ is bounded by the oscillation
of $\nabla J_c$ on the shrinking ball. The function itself is bounded
by $R$ times this oscillation. The normalized energy of the limit
inside $r$ is $r^3a^2$. For $r<t<R$, put $D=(r^{-3}-R^{-3})^{-1}$.
Using the angular mean of $(A_c\cdot\omega)^2$, which is $a^2/3$,
the mean squared gradient is $D^2a^2(2t^{-6}+R^{-6})$. Hence
\[
 \lim_{h\downarrow0}\frac{\E(e_c)}{h^7}
 =r^3a^2+3D^2a^2\int_r^R(2t^{-4}+t^2R^{-6})\dd t=3Da^2 .
\]
Taking $r\downarrow1$ and $R\to\infty$ after the small-gap limit
gives the upper estimate in \eqref{mincost}.

\newpage
\subsection*{A local test for the converse}

We need a lower bound for the energy of $u=f-V_h$ with no trace
prescribed on the two radius-$\lambda$ spheres. In coordinates
$y=x-c$, write $t=|y|$, $A=-A_c$. For an integer $n\ge0$ put
\[
 p(t)=\begin{cases}
  1+2h^3/\lambda^3+\dfrac{3}{n+2}\big[1-(t/h)^{n+2}\big],
     &0\le t\le h,\\[3pt]
  h^3/t^3+2h^3/\lambda^3,&h<t\le\lambda,
 \end{cases}
 \qquad W(y)=p(t)\,A\cdot y .
\]
Both $p$ and $p'$ match at $h$. Since $p(\lambda)+\lambda p'(\lambda)=0$,
the normal derivative of $W$ vanishes at the outer sphere. Its gradient
is Lipschitz for fixed $h,n$. On either side of $h$ we have
$\Delta W=(p''+4p'/t)A\cdot y$. The exterior term is harmonic, giving
\[
 m(y)=-\Delta W(y)=
 \frac{3(n+5)}{h^2}(t/h)^n (A\cdot y)\,\mathbf1_{\{t<h\}} .
\]
For Lipschitz $\psi$, integration by parts on $B_\lambda$ gives
$\int\nabla W\cdot\nabla\psi\dd\nu=\int m\psi\dd\nu$.
The two interface fluxes cancel. Equivalently, the tangential field argument in
Lemma~\ref{green} applies to $\psi\nabla W$.

The density $m$ has zero mass by oddness. Its first moment in the
direction $A$ is independent of the degree,
\[
 \int m(y)(A\cdot y)\dd\nu
 =\frac{3(n+5)|A|^2}{h^{n+2}}\int_0^h t^{n+4}\dd t
 =3h^3|A|^2.
\]
Testing with $W$ and using $p(t)\le p(0)$ and $m(y)(A\cdot y)\ge0$
therefore gives
\[
 \int_{B_\lambda}|\nabla W|^2\dd\nu
 \le 3h^3|A|^2\left(1+2h^3/\lambda^3+3/(n+2)\right).
\]
Inside the core, \eqref{phi} gives the exact difference
\[
 \epsilon_c[u(c+y)-u(c)]
   =\ell_c(y)-h^2[J_c(c+y)-J_c(c)].
\]
Here $J_c(c+y)-J_c(c)=-A\cdot y+o(h)$ uniformly for $t\le h$
and $d\ge b$. Fix $n$ first. Since $|m|\le3(n+5)|A|/h$,
$\int|m|\dd\nu=O_n(h^2)$. More importantly,
$|m|\dd\nu\le3\dd\mu_c(c+y)$ for small $h$, since the latter
density relative to $\nu$ is $2/(h^2t)$ in the core. The test
can therefore use the nonnegative cone errors in \eqref{calibration}.

\newpage
\subsection*{Uniformity over pairs and the fourth coefficient}
Write $\E_c(u)$ for the energy on $B_\lambda(c)$. Integrate the
square of $\epsilon_c\nabla u(c+y)-h^2\nabla W(y)$ and apply the
preceding estimates. Uniformly for $d\ge b$ this gives
\begin{align*}
 \E_c(u)&\ge 2h^2\int m(y)\epsilon_c[u(c+y)-u(c)]\dd\nu
             -h^4\int_{B_\lambda}|\nabla W|^2\dd\nu\\
 &\ge -6h^2 S_c+
  3h^7\left(1-2h^3/\lambda^3-3/(n+2)\right)|A_c|^2+o_n(h^7).
\end{align*}
Indeed the linear part of the difference contributes $6h^7|A_c|^2$.
The Taylor error contributes $h^4 o(h)O_n(h^2)=o_n(h^7)$.
The two balls are disjoint, so summation in \eqref{calibration}
absorbs both negative terms.

For any sequence of gaps tending to zero choose competitors within
$h^8$ of the infimum. The trial gives $\E(f)-E_0=O(h^7)$.
Equations \eqref{calibration} and \eqref{drift} force $d\to2b$,
so eventually $d\ge b$. By compactness every limit pair consists of
antipodes of norm $b$. Thus $|A_v|^2+|A_w|^2\to2a^2$. The lower
limit of $(\E(f)-E_0)/h^7$ is therefore at least $6(1-3/(n+2))a^2$.
Letting $n\to\infty$ proves \eqref{mincost} without assuming attainment.

\paragraph{Conclusion of Theorem~\ref{thm}.}
Since $E_0>0$ at small gaps, \eqref{mincost} gives
\[
 \mathcal F_{b,B}(s)=\frac{(4+Qh)^3}{8+3Qh+6a^2h^4+o(h^4)} .
\]
Set $u=Qh$, $t=Qs=4u+u^2$ and $P(t)=8+3t/4-3t^2/128+11t^3/4096$.
Direct multiplication gives
\[
 (8+3u)P(t)-(4+u)^3
   =\frac{u^4}{4096}(3264+2352u+484u^2+33u^3).
\]
The comparison thus contributes $-51Q^4/131072$ at order $s^4$.
The excess energy contributes $-6a^2/4^4$ since $h/s\to1/4$ and
$(4+u)^3/(8+3u)^2\to1$. This proves \eqref{expansion}.
In particular, with $z$ from Corollary~\ref{opt} at $L=1,D=s$,
\begin{equation}\label{deficit}
 \lim_{s\downarrow0}\frac{16/[z^2(3-z)]-\mathcal F_{b,B}(s)}{s^4}
 =\frac{3a^2}{128}>0 .
\end{equation}
The optimized comparison is sharp through cubic order and strictly
larger for every sufficiently small positive gap, even when $Q=0$.
Theorems~\ref{finiteopt} and~\ref{thm:antipodal} below describe the
optimum for all $0<s\le2b$.
\hfill$\square$

\newpage
\linespread{1.045}\selectfont
\sect{The optimum at a prescribed positive gap}\label{allgaps}
For the class in Section~1 denote the minimum energy by
$m(s)$, with $b,B$ fixed. We give a convergent formula with a bound
on the error at a single level. It uses all pairs. The next section
identifies a pair attaining the minimum by an independent argument.
For comparison, Hynd and Seuffert \cite[Theorem~2.4]{HS} characterize
whole-space Morrey extremals by minimizing the $p$-energy with two
prescribed values, $p>3$ in three dimensions. Here the energy is
quadratic, the gradient is constrained and the outer trace is free.

\paragraph{Finite programs.}
For $h=2^{-n}$ let $P$ and $X$ be finite $h^2$-nets in
$\bB_b$ and $\bB_{B-h}$ respectively, with centers in the indicated
sets. Use the empty set for a negative radius. Assign each point of
$B_{B-h}$ to the first center of $X$ within $h^2$ in a fixed order,
and give $x\in X$ the $\nu$-volume $\omega_x$ of its cell.
The cells are measurable. With $e_i$ the coordinate vectors, set
\[
 N=\{0\}\cup P\cup X\cup\bigcup_{i=1}^3(X+he_i),\qquad
 D_i^hf(x)=\frac{f(x+he_i)-f(x)}{h},\quad
 H_h(f,x)=\sum_{i=1}^3(D_i^hf(x))^2 .
\]
For each ordered pair $u,v\in P$ use variables $(f_x)_{x\in N}$ and
solve
\begin{equation}\label{program}
 \begin{aligned}
 &\text{minimize} &&\sum_{x\in X}\omega_x H_h(f,x)\\
 &\text{subject to}&&f_0=0,\quad |f_x-f_y|\le |x-y|\quad (x,y\in N),\\
 &&& |f_u-f_v-s|\le 2h^2 .
 \end{aligned}
\end{equation}
Let $m_h$ be the least value over the feasible programs. Each minimizes
a convex quadratic on a compact polytope, since
$|f_x|\le |x|$. The nets and weights are independent of the unknown
function. More generally we allow nonnegative weights with quadrature
error at most $(B-h)_+^3 h^2\Lip(g)$ on any Lipschitz integrand $g$.
The cell construction has this property by integration on each cell.

\begin{theorem}\label{finiteopt}
For $0<s\le2b$, the minimum $m(s)$ exists and is positive.
The programs have a feasible pair at every level, and
\begin{equation}\label{finitelimit}
 \mathcal F_{b,B}(s)=\frac{s^3}{m(s)}
        =\lim_{n\to\infty}\frac{s^3}{m_{2^{-n}}}.
\end{equation}
For $2h^2<s$ set $\Gamma=2h^2+(6+2\sqrt{2b})h$. Then
\begin{equation}\label{finitebounds}
 m_h-12B^3h\ \le\ m(s)\ \le\
 m_h+12B^3h+9B^2h+36B^2\Gamma .
\end{equation}
The left endpoint is eventually positive. Dividing $s^3$ by the
two endpoints in reverse order then encloses the optimum.
For $s>2b$ there are no admissible pairs.
\end{theorem}

\begin{proof}
The diameter bound is necessary, and an affine function of slope
$s/(2b)$ suffices. We can subtract a constant and use the real
Lipschitz extension theorem to work with global $1$-Lipschitz
functions vanishing at zero. These operations preserve the difference
and the energy in the open ball. For any feasible function its
energy is positive, since a zero weak gradient on a ball implies
constancy. Equivalently one can realize a gap
$\min(s,2(B-b))$ along the segment and apply \eqref{affine}.

\paragraph{Approximation from below.}
Define $E_h(f)=\int_{B_{B-h}} H_h(f,x)\dd\nu(x)$.
Halving $h$ writes each quotient as the mean of the two successive
half-step quotients. Jensen's inequality and translation give
$E_h\le E_{h/2}$, since both starting regions lie in $B_{B-h/2}$.
Differentiability almost everywhere and $H_h\le3$ give
$E_h(f)\uparrow\E(f)$ by dominated convergence. At a fixed scale
$E_h$ is continuous under pointwise convergence in the Lipschitz class.

Each quotient has absolute value at most one and Lipschitz constant
at most $2/h$. Hence $\Lip(H_h)\le12/h$ and the quadrature error is
at most $12B^3h$. Restricting to the nodes and moving the two points
to $P$ costs at most $2h^2$ in their difference. This proves feasibility
and $m_h\le\inf\E+12B^3h$.

Extend finite minimizers with Lipschitz constant one. On a subsequence
realizing $\liminf m_h$, take a further subsequence converging locally
uniformly by Arzel\`a--Ascoli, with both points converging as well.
The limit $f$ has the exact difference $s$. For any fixed dyadic $k$
the energies $E_k$ on this subsequence are eventually bounded by
$m_h+12B^3h$, by monotonicity and the quadrature estimate. Pass to
the limit and then let $k\downarrow0$. We obtain
$\E(f)\le\liminf m_h\le\limsup m_h\le\inf\E$, proving attainment,
\eqref{finitelimit} and the lower bound in \eqref{finitebounds}.

\paragraph{Smoothing at the difference scale.}
For a fixed level let $f$ extend a finite minimizer and average its
translates over $[0,h]^3$ to obtain $g$. This preserves the Lipschitz
bound and $|g-f|\le3h$. The derivative $\partial_i g$ is the average
of $D_i^hf$ over shifts in the other two coordinates, by the fundamental
theorem of calculus. These shifts have length at most $2h$. Jensen's
inequality and translation therefore bound the energy on $B_{B-3h}$
by $E_h(f)$. The remaining volume is at most $9B^2h$, including
when $3h\ge B$. Thus
\[
 \E(g)\le m_h+12B^3h+9B^2h .
\]

\paragraph{Restoring the separation.}
Let $u,v$ be the selected nodes and $d=|u-v|\ge s-2h^2>0$.
If $d\ge s$, keep them. Otherwise put $p=b(u-v)/d$ and move
$u,v$ a fraction $t=(s-d)/(2b-d)$ of the way to $p,-p$,
respectively. The new points $a,c$ stay in $\bB_b$ and have
distance $s$. The parallelogram identity gives
\[
 (|p-u|+|{-p}-v|)^2
 \le |u+v|^2+(2b-d)^2\le 4b(2b-d).
\]
Multiplication by $t^2$ bounds the squared total displacement by
$4bt(s-d)\le8bh^2$. In either case $|a-c|\ge s$ and
$g(a)-g(c)\ge s-\Gamma$. This estimate also works at $s=2b$.

\paragraph{Restoring the values.}
Put $C(x)=g(c)+s-|x-a|$, $G=\max(g,C)$ and $q=G-g$. Then
$0\le q\le\Gamma$, $G$ is $1$-Lipschitz and $G(c)=g(c)$.
Since $G(a)-G(c)\ge s$, the segment realizes the required gap.
It remains to prove
\begin{equation}\label{clipcost}
 \E(G)-\E(g)\le36B^2\Gamma .
\end{equation}
For an independent dyadic step $0<r<B$, let $w=re_i$ and write
$\Delta f(x)=f(x+w)-f(x)$. Since $G-C=(g-C)_+$, the contraction
property of the positive part gives
\[
 (\Delta G)^2-(\Delta g)^2\le 2\Delta C\,\Delta q .
\]
Define $J(x)=r\Gamma+(C(x)-C(x-w))(q(x)-\Gamma)$.
Then $0\le J\le2r\Gamma$. Concavity of $C$ along the line gives
$\Delta C(x)\le C(x)-C(x-w)$, so that
$\Delta C\,\Delta q\le\Delta J$. Translation of $B_{B-r}$
by $w$ stays inside $B_B$. Consequently
\[
 \frac{2}{r^2}\int_{B_{B-r}}\Delta J\dd\nu
 \le\frac{4\Gamma}{r}\bigl(B^3-(B-r)^3\bigr)\le12B^2\Gamma .
\]
Sum over the three directions and let $r\downarrow0$ to obtain
\eqref{clipcost}. This proves the upper bound in \eqref{finitebounds}.
\end{proof}

The bounds determine the value to arbitrary accuracy given the
finite minima. They can also be used with lower and upper bounds
on those minima. No assertion of computational efficiency is made.

\sect{Antipodal reduction at every gap}\label{geometry}

\begin{theorem}\label{thm:antipodal}
Let $0<b<B$, $0<s\le 2b$ and $|e|=1$. If $f$ is $1$-Lipschitz
on $\bB_B$ and $f(v)-f(w)=s$ for $v,w\in\bB_b$, there is a
$1$-Lipschitz $g$ on $\bB_B$ with
\[
 g(be)=s,\qquad g(-be)=0,\qquad 0\le g\le s,\qquad \E(g)\le\E(f).
\]
Consequently the minimum energy for the gap is attained at the
prescribed antipodes. With these two values fixed, the minimizing
function is unique.
\end{theorem}

\begin{proof}
Apply \cite[Corollary~7]{Moving} with $n=3$ and unit weight. The two
plates have radius zero. The comparison and attainment follow
because multiplication of the Dirichlet integral by $3/(4\pi)$
preserves the minimizing functions and all energy inequalities.
Corollary~6 of the same paper gives uniqueness for the prescribed
values, including at $s=2b$.
\end{proof}

\paragraph{The mechanism of comparison.}
For $p,q\in\bB_b$ put
\[
 L_p(x)=(s-|x-p|)_+,\qquad U_q(x)=\min\{s,|x-q|\}.
\]
For a $1$-Lipschitz $u:\bB_B\to[0,s]$ the two requirements
$u(p)=s$ and $u(q)=0$ are equivalent to $L_p\le u\le U_q$.
Indeed the Lipschitz inequalities from the two points give the
bounds, and evaluation at the centers gives the converse.

Take a trial $f$ in Theorem~\ref{thm:antipodal}, subtract $f(w)$
and clip to $[0,s]$. This gives a competitor between $L_v$ and
$U_w$. Write $M(p,q)$ for the infimum of the ordinary Dirichlet
integral between the two obstacles over $H^1(B_B)$. The comparison
and Lipschitz conclusion of \cite[Theorem~1]{Moving}, with dimension
three, constant weight and both final radii equal to $b$, give
\[
 M(be,-be)\le M(v,w)\le (4\pi/3)\E(f)
\]
and a $1$-Lipschitz minimizer $g$ for the left side. The obstacle
inequalities hold everywhere for its continuous representative.
The equivalence above gives the prescribed values, and multiplication
by $3/(4\pi)$ gives $\E(g)\le\E(f)$. The full distance inequalities
are essential in the Sobolev formulation.

\paragraph{What moves the centers.}
Hynd and Seuffert \cite[Theorem~1.3]{HSorder} order whole-space
Morrey extremals on spheres about the midpoint. Here, after aligning
the centers at $re,-te$, Gaussian averaging with radial drift preserves
height order on every sphere about $ce$ for $-t\le c\le r$.
For instance, reflection across $x\cdot e=r$ pairs points at the
same distance from $re$. The violation $(L_{re}-u)_+$ is smaller
on the upper side. This gives the sign of the first variation of
the integrated squared violation when $r$ increases. The analogous
reflection at $-te$ controls the other motion.

\paragraph{Two limiting arguments.}
The companion paper passes to a weak Neumann equation before
moving the centers. The Lean development for these particular cones
instead compares discrete Gaussian costs. It controls the asymmetry
of the transition kernel, subdivides the motion and then removes
the approximations. This proves the three-dimensional
comparison, including $s=2b$. The weighted proof in \cite{Moving} uses
the Sobolev graph completion. Appendix~\ref{stress} gives a third route,
by varying the positions of two small balls. Only this last proof
uses elliptic regularity.

\begin{corollary}\label{pinned}
One convex program per level suffices. In \eqref{program} replace
$P$ by $\{be,-be\}$, omit the search over ordered pairs and impose
$f_{be}-f_{-be}=s$ exactly. If the value is $p_h$, then for every $h$
\begin{equation}\label{pinnedbounds}
 p_h-12B^3h\le m(s)\le p_h+12B^3h+225B^2h,\qquad
 \mathcal F_{b,B}(s)=\lim_{n\to\infty}\frac{s^3}{p_{2^{-n}}}.
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:antipodal} we can restrict a minimizer at
these poles to the nodes after subtracting its value at the
origin. This gives the lower bound for $m(s)$ by quadrature.
Conversely, extend a minimizing vector and average as in
Theorem~\ref{finiteopt}. The loss in the difference is at most
$6h$ and the poles already have sufficient separation. Apply
\eqref{clipcost} with $\Gamma=6h$ and realize the desired difference
on the segment. The shell and the cone cost at most
$(9+36\cdot6)B^2h$. Positivity of $m(s)$ gives the limit.
\end{proof}

For example, choose a maximal $h^2$-separated net $X$.
Volume comparison with balls of radii $h^2/2$ and $h^2$ shows that,
for fixed $B$ and small $h$, the pinned program has order $h^{-6}$
variables and order $h^{-12}$ pairwise constraints. Pinning removes
the search over pairs while retaining the error certificate.

\paragraph{All minimizers.}
Write $g$ for the unique minimizer with the fixed pole values.
For any orthogonal map $R$, uniqueness gives $g(Rx)=g(x)$ if
$Re=e$ and $g(Rx)=s-g(x)$ if $Re=-e$. In particular the second
identity holds for reflection in the equatorial plane.

Suppose $(f,v,w)$ attains $m(s)$. Then
$f-f(w)$ solves the plate problem with values $s,0$ at $v,w$ in
dimension three, with unit weight and both radii zero. The energy
differs only by a constant factor. By \cite[Theorem~9]{Moving},
$|v|=b$ and $w=-v$. For every orthogonal map $T$ with $Tv=be$,
invariance of the energy and fixed-pole uniqueness give
\[
 f(x)=g(Tx)+f(w) \qquad (x\in\bB_B).
\]
Conversely, suppose $|v|=b$, $w=-v$ and the formula holds for every
such $T$. Choose one, which exists since $|v|=b$. Invariance gives
$\E(f)=\E(g)=m(s)$.

\newpage
\linespread{1.075}\selectfont
\sect{Application to the Lieb--Oxford inequality}\label{application}
The only oscillation estimate used here is \eqref{affine}. In this section
and Appendix~\ref{screen}, $a$ and $s$ denote packing parameters.
Let $r\colon\R^3\to(0,\infty)$ be 1-Lipschitz, $q=1/r$, and suppose
$\int(q^4+|\nabla q|^2)\dd\nu<\infty$. One example is the radius
enclosing a prescribed charge around each point in the setting of
\cite{Palsson,original}. Fix $0<t_0<e<1$, $e/4<B-b$ and $Q\ge0$.
For each $y$, put $R=r(y)$ and
\[
 d_y=R^{-1}\operatorname{osc}_{\bB_{bR}(y)}r,\quad
 w(y)=(1-d_y)^3\mathbf1_{\{d_y\le e\}},\qquad w_0=(1-t_0)^3.
\]
For $k\ge0$ define
\begin{align*}
 c_k(t)&=8(1+t)^3+\tfrac34 k t(1+t)^2,\\
 P(k)&=\max\left\{\frac{w_0c_k(e)}{e^3},\,
 \max_{t_0\le t\le e}\frac{[w_0-(1-t)^3]c_k(t)}{t^3}\right\},\\
 F(k)&=P(k) B^3\left(1+3\log\frac{1+e}{1-e}\right).
\end{align*}
\begin{corollary}\label{pack}
The loss of packing weight satisfies
\begin{equation}\label{loss}
 \int (w_0-w)q^4\dd\nu\le F(Q)\int|\nabla q|^2\dd\nu .
\end{equation}
\end{corollary}
\begin{proof}
If $d_y>t_0$, let $t=\min(d_y,e)$. The function $\widehat r(x)=r(y+Rx)/R$ is 1-Lipschitz.
Its range on the connected compact ball $\bB_b$ is a closed interval
of length at least $t$ containing $1$. Choose a subinterval
$[\alpha,\alpha+t]$ containing $1$. Clamp $1/\widehat r$ to
$[1/(\alpha+t),1/\alpha]$ to obtain $f$.
The endpoint gap is $D=t/[\alpha(\alpha+t)]$, and
$L=\alpha^{-2}$ is a Lipschitz bound. Since $D/(4L)\le e/4$,
\eqref{affine} yields
\[
 t^3\le\left[8\alpha(\alpha+t)^3+
    \tfrac34 Q t\alpha^2(\alpha+t)^2\right]\E(f)
 \le c_Q(t)R\Gamma_y ,
\]
where $\Gamma_y$ integrates $|\nabla q(x)|^2\dd\nu(x)$ over
$|x-y|\le BR$ and $(1-e)R\le r(x)\le(1+e)R$.
Indeed $\alpha\le1$, clamping restricts the gradient to this band,
and rescaling contributes $R^4/R^3=R$.
Thus $(w_0-w(y))q(y)^4\le P(Q)R^{-3}\Gamma_y$ by the two cases
in the maximum. For $d_y\le t_0$ the left side is nonpositive.

The oscillations depend continuously on $y$ by rescaling to a fixed ball. Apply Tonelli to the nonnegative majorant. For fixed $x$, put
$r_\pm=r(x)/(1\mp e)$. Then $r_-\le R\le r_+$ and
$|x-y|\le BR$. The integral in $y$ is bounded by
$\int_0^{Br_+}3s^2\max(r_-,s/B)^{-3}\dd s
=B^3(1+3\log(r_+/r_-))$, proving \eqref{loss}.
\end{proof}

\paragraph{Example.}
For $(b,B,t_0,e)=(2.415,2.51,0.013,0.08)$, the correction
$k_0=4\theta((1-\theta)^{-1}+1)/B$ in \cite{original} is about
$21.34037$, while $Q$ is about $12.49548$. We obtain
\[
 516000<F(Q)<518000,\qquad 524000<F(k_0)<526000 .
\]
These bounds use the same formula for $F$. To check them, bound the
logarithms by the series for $2\operatorname{arctanh}$ with a geometric
tail bound, using $100$ terms at $\theta$ and $10$ at $e$. For lower bounds on $P$ test $t=0.0197$ and
$0.01975$, respectively. For upper bounds divide $[t_0,e]$ into
$6700$ equal intervals. Use the right endpoint in the increasing
numerator and the left in the denominator, and check the separate
term at $e$.

\newpage
\linespread{1.035}\selectfont
\subsection*{Effect on the Lieb--Oxford coefficient}
We isolate the effect of the local estimate in the reduction of
\cite[\S\S1, 3--5]{original}. With the parameters of the preceding example, set
\[
 A=\int q^4\dd\nu,\qquad E=\int|\nabla q|^2\dd\nu,\qquad
 W=\int wq^4\dd\nu .
\]
Keep the other parameters fixed. Write $z=0.986$, $u=z^3$,
$h_*=(1-u)/3$, $s=u+h_*$, $\ell=0.92$, $a=0.9974$, $\kappa_0=1.12256$,
$\tau=0.0012$ and $g=(1-z)^2(2+z)/2$. Define
\begin{align*}
 M&=\frac9{20}\left(\frac{8z^6}6-\frac{15z^7}7+
             \frac{10z^9}9-\frac{3z^{11}}{11}\right),&
 G&=\frac{6z^2}{M},\\
 Q_*&=\frac{1+2(1-s)/3}{z^2},&
 P_*&=\frac{12}{z^2 h_*(1-s)^2},\\
 T&=\frac{4(1+1.411/\ell)^3}{5\ell\kappa_0},&
 p&=w_0-\frac1{\kappa_0u}-\tau>0 .
\end{align*}
For a nonnegative packing factor $F$, put
\begin{align*}
 C_{\rm pair}&=\frac{6(1.42)^3}{a(2+a)(1-a)\ell^7(0.96)^3g^2\kappa_0 u},
 & H(F)&=G\left(F+\frac{T^2}{4\tau}\right)+pP_*,\\
 \delta(F)&=\frac{pQ_*}{\max\{200H(F),C_{\rm pair}\}},
 & C(F)&=\left(\frac9{10}-\delta(F)\right)(4\pi/3)^{1/3}.
\end{align*}

\begin{proposition}\label{conditional}
Assume the radius hypotheses of Section~\ref{application}. Suppose $I>0$, $J,L\ge0$
and $X,Z\in\R$ satisfy
\begin{align*}
 X&\le\tfrac9{10}I-J/200-L,\qquad
 Q_*I-P_*J\le A,\qquad E\le GJ,\\
 W-T\sqrt{AE}&\le Z\le A/(\kappa_0u)+C_{\rm pair}L .
\end{align*}
Then $(X/I)(4\pi/3)^{1/3}\le C(F(Q))$.
\end{proposition}
\begin{proof}
Take $F=F(Q)$. Insert $W\ge w_0A-FE$ from \eqref{loss} and use
$T\sqrt{AE}\le\tau A+T^2E/(4\tau)$. This yields
$pA\le(F+T^2/(4\tau))E+C_{\rm pair}L$ and hence
$pQ_*I\le H(F)J+C_{\rm pair}L$. Divide by the maximum in
$\delta(F)$ to get $\delta(F)I\le J/200+L$.
\end{proof}

In \cite{original}, $X$ is the indirect energy deficit, $I$ the integral of
the density to power $4/3$, and our $Z$ denotes its $Z/(\kappa u)$.
Appendix~\ref{screen} constructs these quantities and verifies all five
hypotheses for the reduction to smooth densities.

Since $C$ is
nondecreasing in $F$, inserting the four endpoints from Section~\ref{application} gives
\begin{align*}
 1.450792758613761655&<C(F(Q))<1.450792758613765506,\\
 1.138\cdot10^{-14}&<C(F(k_0))-C(F(Q))<1.898\cdot10^{-14}.
\end{align*}
The decrease from $1.4507927586138193564760189$, the number printed
in \cite{original}, lies between
$5.385$ and $5.771$ times $10^{-14}$. That larger difference includes
tighter numerical bounds, in particular the use of the exact logarithm
in Section~\ref{application} in place of its rational upper bound.

\newpage
\linespread{1.035}\selectfont
\subsection*{The global bound for a fixed particle number}
To apply Proposition~\ref{conditional} one must verify its five inequalities
for the same radius and the same observable $Z$. Appendix~\ref{screen}
does this and completes the proof of the following theorem.

\begin{theorem}\label{law}
Let $N\ge0$ be an integer and $\mathbb P$ a probability measure on
$(\R^3)^N$. Assume that the sum of its coordinate marginals is
$\rho(x)\dd x$, where $\rho\ge0$ is integrable. Then
\begin{equation}\label{physical}
 \frac12\iint\frac{\rho(x)\rho(y)}{|x-y|}\dd x\dd y
 \le \mathbb E_{\mathbb P}\sum_{i<j}\frac1{|x_i-x_j|}
       + C(F(Q))\int\rho(x)^{4/3}\dd x .
\end{equation}
The terms take values in $[0,\infty]$, with infinite pair cost at a
collision. In particular, the infimum $C_{\rm LO}$ of admissible
nonnegative coefficients for finite energies and all fixed particle
numbers satisfies
\[
 C_{\rm LO}\le C(F(Q)) < 1.450792758613765506 .
\]
\end{theorem}
The interval above encloses our coefficient. Its
left endpoint gives no lower bound on $C_{\rm LO}$. P\'alsson's
formally verified coefficient \cite[p.~7]{Palsson} is
$0.9(4\pi/3)^{1/3}-4835975862049408\cdot10^{-38}$. It exceeds
our rounded upper endpoint by between $1.05717063$ and $1.05717066$
times $10^{-12}$. Patel \cite{Patel} reports a smaller bound
by capped thinning. Petkov \cite[Table~1 and \S7.2]{Petkov} gives
a smaller conditional bound. Yong Li \cite[Theorem~1]{Li} obtains
$C_{\rm LO}<1.450791791420$ by a different argument. Our Lean adaptation
of Li's proof gives $C_{\rm LO}<1.450791776106$
\cite[Corollary~2]{LiLean}. The present bound measures the effect of
the two-point estimate.

\linespread{1.055}\selectfont
\sect{Verification and provenance}
\paragraph{Lean results.}
The proof archive~\cite{Archive} uses Lean~4.33.1 and Mathlib \texttt{0df444a}.
The local results are in namespace \texttt{Neumann}.
The declarations \texttt{weak\_green\_identity}, \texttt{coulomb\_formula}
and \texttt{dipole\_maximum} give the analytic identities. The results
\texttt{two\_point}, \texttt{best\_affine}, \texttt{optimized} and
\texttt{packing} cover the local inequalities. The numerical enclosures
use rational inequalities in Lean and have a separate grid check.

\paragraph{Small gaps.}
In \texttt{SmallGap} the Lipschitz bound is local to $\bB_B$.
The values outside do not affect the gradient in $B_B$.
The proof of \texttt{gap\_energy\_bound} gives positivity at small
gaps, extended to all gaps by \texttt{exact\_energy\_pos}.

The proof of \texttt{energy\_calibration} gives \eqref{calibration}.
The results \texttt{fieldSize\_antipodal} and \texttt{uniform\_field}
identify the slope and control Taylor errors for moving centers.
The trial uses \texttt{dipolePatch\_admissible}, the exact linear
energy in \texttt{dipolePatchCore\_volume} and the error estimate
\texttt{dipolePatch\_cost}. The test uses \texttt{density\_moment},
\texttt{localized\_flux} and \texttt{two\_poles}.
The proofs of \texttt{sharp\_patch} and \texttt{sharp\_lower\_cost}
give both sides of \eqref{mincost} with arbitrary positive tolerance.
The lower estimate splits pairs by distance from the diameter.
In \texttt{FourthGap}, \texttt{small\_gap\_fourth\_order} proves
\eqref{expansion} and \texttt{small\_gap\_optimized\_loss} proves
\eqref{deficit}. A separate test expands $Q$, $a$ and $z$.

\paragraph{All gaps.}
The proof of \texttt{finite\_gap\_optimum} uses the original supremum.
The finite programs attain their minima by \texttt{finiteMinimum\_mem}.
The enclosures in Theorem~\ref{finiteopt} follow from
\texttt{finite\_gap\_bounds} and \texttt{finite\_ratio\_bounds}.
Theorem~\ref{finiteopt} is independent of Theorem~\ref{thm:antipodal}.
The result \texttt{heat\_antipodal} proves the comparison
and \texttt{heat\_realizesMinimum} places a minimizing pair at the
prescribed poles. Uniqueness is in \texttt{fixed\_poles\_solution}.
The results \texttt{heat\_pinned\_bounds} and \texttt{heat\_pinned\_limit}
give \eqref{pinnedbounds} without any elliptic hypothesis.

\paragraph{Equality and symmetry.}
The two proofs use different normalizations of the Dirichlet
integral. The module \texttt{RotationClassification} relates them.
It uses the companion's rigidity theorem to prove that each optimal
pair is a diameter. The statement \texttt{minimizer\_classification}
gives the equivalence in Section~\ref{geometry}. The theorem
\texttt{pole\_symmetries} covers every
orthogonal map preserving or reversing the pole direction.

\paragraph{Global bound.}
In \texttt{Neumann.Endpoint} the file \texttt{GlobalBound} completes
the application of Proposition~\ref{conditional}. The proofs of
\texttt{screening}, \texttt{charge\_bounds} and
\texttt{transport\_and\_overlap} supply all five estimates to
\texttt{smooth\_gain}. The result \texttt{global\_endpoint} gives the
analytic coefficient for finite energies. Applying
\texttt{classical\_endpoint} to \texttt{smooth\_gain} gives
\eqref{physical}. The declaration \texttt{lieb\_oxford} displays the
extended integral inequality at the decimal bound, and
\texttt{global\_infimum} gives the strict comparison in Theorem~\ref{law}.

Of 60 modules from P\'alsson's Lean~4.36.0 archive \cite{Palsson},
we adapted 36 and kept 24 unchanged. The smooth step allows
positive $C^4$ densities with the stated decay bounds.
We rebuild from source, check for axioms beyond propositional
extensionality, classical choice and soundness of quotients, and
replay over Mathlib. For Gaussian recursion we replay the logical
definition and omit one compiler-generated helper.
The comparison with P\'alsson has a separate arithmetic check.

\paragraph{Prior work and methodology.}
For Lipschitz tests against charge fluctuations see
\cite[\S2.3, Lemma B.5]{AS}, and for radial smearing see
\cite[(14)]{LLS}. The packing construction follows
\cite{Palsson,moussan,original}. The earlier estimate \cite{original}
dropped the mutual interaction. Subsequent adaptations include
\cite{rongou,Petkov}. The sharp coefficients, finite programs and
geometric reduction came later. We learned of the problem through
\href{https://lefttosolve.com/physics/p/lieb-oxford-inequality-optimal-constant}{Left to Solve}.
The author asked for the expansion and the optimum at positive gaps.
OpenAI Codex drafted the text, generated the new Lean proofs and checks,
ported the cited code and assisted with derivations and literature searches.
A review by Claude suggested applying \cite[Theorem~9]{Moving} to classify
all minimizers. Further reviews by Claude and Gemini informed
the exposition and the division into appendices. Independent human specialist review is pending.

\newpage
\appendix
\linespread{1.045}\selectfont
\sect{An independent proof by axial stress}\label{stress}
We give an independent proof of Theorem~\ref{thm:antipodal}.
The distinction between direction and radius is important here.
Reflection in a plane through the origin changes directions.
Here, to move the points outward, we prescribe constant values on small
balls and penalize gradients larger than one. The first variations
for the two translations can then be read from a single function
on a meridian. The outer boundary determines where this function
can attain its maximum.

\begin{proof}
Take $e=e_3$ and write $z=x_3$. Subtract $f(w)$ and clip to $[0,s]$.
For a reflection $\sigma$ in a plane through the origin, polarization
puts $\max(f,f\circ\sigma)$ on the chosen side and the minimum on the
other. It preserves the Lipschitz bound, since the formulas agree on
the plane and each applies on a convex half-ball. It also preserves
the integral of any continuous function of $|\nabla f|$ by pairing
reflected points. The same integral identity holds in $H^1$ whenever
the integral is finite, by the Sobolev rules for maxima and minima
and the matching traces.

Set $r_0=|v|$, $t_0=|w|$. If $r_0>0$, rotate $v$ to $r_0e$.
Unless $w=-t_0e$ already, polarize toward $e$ with plane normal
$w+t_0e$. Reflection takes $w$ to $-t_0e$, and the upper value
stays at $r_0e$. If $r_0=0$, just rotate $w$ to $-t_0e$.
Denote the resulting function by $f_0$. We have $r_0+t_0\ge s$
and $\E(f_0)\le\E(f)$. If $s=2b$, then $2b\le |v-w|\le
|v|+|w|\le2b$. Thus $|v|=|w|=b$ and $w=-v$, by the
parallelogram law. Rotation and clipping already prove the
comparison in this case. For smaller gaps the remaining problem
is to increase $r_0,t_0$ without increasing the energy.

\paragraph{Two balls with constant values.}
Choose $0<\delta<\min(B-b,s/2)$. For
$r\in[r_0,b]$, $t\in[t_0,b]$ set
\[
 D_+=B_\delta(re),\qquad D_-=B_\delta(-te),\qquad
 \Omega=B_B\setminus(\overline D_+\cup\overline D_-).
\]
The closed balls are disjoint and strictly inside $B_B$. Prescribe
$u=s-\delta$ on $D_+$ and $u=\delta$ on $D_-$. For $m>0$ use
\[
 F(q)=\tfrac12q^2+m h(q),\qquad
 h(0)=h'(0)=0,\qquad
 h''(q)=
 \begin{cases}
 0 & (0\le q\le1),\\
 \exp(-1/(q-1)) & (q>1).
 \end{cases}
\]
Write $\Phi(p)=F(|p|)$ and $A(p)=D\Phi(p)=a(|p|)p$, with $a(0)=1$.
The two eigenvalues of $DA$ away from zero are $F''(q)$ and
$F'(q)/q$, the latter with multiplicity two. Hence
$I\le DA\le(1+m)I$ everywhere. Minimize
$J(u)=\int_{B_B}\Phi(\nabla u)\dd x$ jointly over the rectangle
of centers and $H^1(B_B)$ functions with the prescribed values.
At $(r_0,t_0)$, clipping $f_0$ to $[\delta,s-\delta]$ gives an
admissible function by the Lipschitz bound. We may clip all
competitors to this interval. Weak compactness in $H^1$, compactness
of the rectangle and convex lower semicontinuity give a minimizer.
Indeed, each compact subset of a limiting open ball lies in the
corresponding moving ball eventually, so the values pass to the limit.
For fixed centers strict convexity gives uniqueness, since the two
values fix the additive constant. In particular $u$ is axially
symmetric. In $\Omega$ it satisfies
\[
 \int_\Omega A(\nabla u)\cdot\nabla\varphi\dd x=0
\]
for every $\varphi\in H^1(\Omega)$ with zero trace on the two inner
spheres. There is no restriction on its outer trace.

\paragraph{Regularity up to the spheres.}
For a boundary sphere of radius $R$ and center $c$ use an
inversion-invariant collar $Re^{-\eta}<|x-c|<Re^\eta$, where
$\eta>0$ is small enough to miss the other two spheres. Set
$I_c(x)=c+R^2(x-c)/|x-c|^2$. Extend $u$ from $\Omega$ by $u\circ I_c$
across the outer sphere, and by $2d-u\circ I_c$ across an inner sphere
of value $d$. Denote this local $H^1$ extension by $U$. It solves
\[
 \operatorname{div}\mathcal A(x,\nabla U)=0,\qquad
 \mathcal A(x,p)=\lambda^2 A(p/\lambda),\qquad
 \lambda=\begin{cases}
 1 &\text{in }\Omega,\\
 R^2/|x-c|^2 &\text{on the reflected side}.
 \end{cases}
\]
Indeed $DI_c$ is a scalar times an orthogonal map and $A$ commutes
with orthogonal maps. Changing variables in the reflected integral
adds the reflected test function at the outer sphere and subtracts it
at an inner sphere, giving zero trace there. This also explains the
power two in dimension three.

The two formulas for $\lambda$ agree on the sphere. On a smaller
collar $\lambda$ is Lipschitz and bounded above and away from zero.
Its weak first derivatives have no surface term. Thus $D_p\mathcal A$ is bounded and uniformly elliptic,
and $|\partial_x\mathcal A(x,p)|\le C|p|$ almost everywhere.
These bounds give $U\in H^2_{\rm loc}$. In detail, a coordinate
difference quotient $V_\tau=(U(\cdot+\tau e_j)-U)/\tau$ solves
\[
 \operatorname{div}(M_\tau\nabla V_\tau+G_\tau)=0
\]
locally, where $M_\tau$ averages $D_p\mathcal A$ between the two
gradients at the translated point and $|G_\tau|\le C|\nabla U|$
comes from varying $x$ alone. Testing with $\eta^2 V_\tau$ for a
smooth cutoff $\eta$ gives
\[
 \int\eta^2|\nabla V_\tau|^2
 \le C\int\bigl(|\nabla\eta|^2 |V_\tau|^2+\eta^2|\nabla U|^2\bigr).
\]
The right side is locally bounded uniformly for small $\tau$.
Now $\nabla U\in L^6_{\rm loc}$ by Sobolev embedding. Each $U_j$
solves the differentiated equation with matrix
$D_p\mathcal A(x,\nabla U)$ and divergence data
$\partial_{x_j}\mathcal A(x,\nabla U)\in L^6_{\rm loc}$, the
partial derivative here holding $p$ fixed. Serrin's interior
estimate \cite[Theorem~8]{Serrin64} gives $U_j\in C^{0,\alpha}_{\rm loc}$
for some $\alpha>0$. To check the hypotheses, write the flux as
$Mp+G$ with $M\ge\kappa I$. After multiplication by $2/\kappa$,
the error terms in the growth and coercivity bounds are at most
$2|G|/\kappa$ and $|G|^2/\kappa^2$. On relatively compact balls
these belong to $L^6$ and $L^3\subset L^2$, respectively.
With dimension three, growth exponent two and $\epsilon=1/2$,
the coercivity error belongs to the $L^2$ class in
\cite[(6)--(7), p.~251]{Serrin64}. The $L^6$ bound on the growth
error gives the stronger condition just before Theorem~8 on
p.~269. See also \cite[Theorem~8.22]{GT} for the linear equation.
The same argument with $\lambda=1$ applies
in the interior. Hence $u\in H^2(\Omega)\cap C^1(\overline\Omega)$.
The even extension gives $\partial_n u=0$ on the outer sphere.
All estimates here may depend on $m,\delta$ and the centers.

\paragraph{Strict angular monotonicity.}
Polarize $u$ on the full ball toward $e$ in any plane through the
origin with $e$ strictly on the chosen side. Both prescribed values
are preserved. Indeed the point of a reflected pair on the chosen
side is at least as close to $re$ as its partner, and the reverse
holds for $-te$. This includes a center at zero. Uniqueness therefore
fixes $u$ under every such polarization. Any two points of equal
radius and different heights are interchanged by one such reflection,
so $u$ is nondecreasing in height on each centered sphere. Thus
\[
 K=x_1u_z-z u_{x_1}\ge0\qquad (x_1>0)
\]
in $\Omega$ and also in the even extension across the outer sphere.
Differentiating along rotations in the $(x_1,z)$ plane gives
\[
 \operatorname{div}\bigl(D_p\mathcal A(x,\nabla U)\nabla K\bigr)=0
\]
in the interior and across that sphere. Here $\lambda$ is radial
about the origin in the outer collar, so every rotation $S$ satisfies
$S^T\mathcal A(Sx,Sp)=\mathcal A(x,p)$ there. For a fixed compact
test support in the domain extended across the outer sphere,
sufficiently small rotations avoid both holes. We can therefore
differentiate the weak formulation using $H^2$ regularity and
bounded $D_p\mathcal A$.

To check connectedness, write $\rho=\sqrt{x_1^2+x_2^2}$. The
open meridian away from the axis has the form
\[
 -B<z<B,\qquad
 L(z)=\max_{c\in\{r,-t\}}\sqrt{(\delta^2-(z-c)^2)_+}
 <\rho<\sqrt{B^2-z^2}.
\]
The lower and upper radii are continuous and strictly separated.
Linear interpolation between them parametrizes the meridian
homeomorphically by an open rectangle. Adding the angular coordinate
in $(-\pi/2,\pi/2)$ gives the half-domain $x_1>0$. This description
also works with a slightly larger outer radius in the collar.
By Harnack's inequality \cite[Theorem~5]{Serrin64},
\cite[Theorem~8.20]{GT}, $K$ is positive
or identically zero in this connected half-domain. The additive
term in that inequality vanishes for the homogeneous equation. In the latter case axial symmetry makes $\nabla u$
radial throughout $\Omega$ away from the origin. Locally in spherical
coordinates $u$ would depend only on $R=|x|$, and the equation would
make $R^2a(|u_R|)u_R$ constant. These constants agree by connectedness
of $\Omega\setminus\{0\}$ and vanish at the outer sphere. This
contradicts the distinct inner values. In particular, on the meridian
$x_1=\rho>0$, $x_2=0$, we have
\[
 |\nabla u|>0\quad\text{in the open meridian and on its outer arc}.
\]

\paragraph{The axial stress.}
Write $q=|\nabla u|$ and
$T=F(q)I-a(q)\nabla u\otimes\nabla u$. The equation and chain rule
give $\operatorname{div}T=0$ in $\Omega$, with
$T\in H^1(\Omega)\cap C(\overline\Omega)$. Test the axial row in
three dimensions against $\psi(\rho,z)$ with smooth compact support
in the open meridian away from the axis. Integrating in angle gives
\[
 0=2\pi\int\!\!\int
   \rho\bigl(T_{z\rho}\,\psi_\rho+T_{zz}\,\psi_z\bigr)\dd\rho\dd z .
\]
Thus $\partial_\rho(\rho T_{z\rho})+\partial_z(\rho T_{zz})=0$
in distributions on the meridian. There is a function $P$ with
\[
 P_\rho=\rho\bigl(F(q)-a(q)u_z^2\bigr),\qquad
 P_z=\rho a(q)u_\rho u_z .
\]
Indeed the one-form is continuous and closed in distributions.
Mollification on disks gives local primitives, which glue since the
meridian is simply connected. The gradient extends continuously to
the piecewise smooth Lipschitz boundary. In a boundary chart, nearby
interior points can be joined by paths of length at most a constant
times their distance. Integrating first the bounded gradient and then
its difference from the limiting gradient gives a continuous extension
of $P$ and the displayed derivative relative to the closed meridian,
including its corners. Since $qF'(q)>F(q)>0$ for $q>0$, the two derivatives
cannot vanish together in the open meridian. In fact $P_z=0$
forces either $u_z=0$ or $u_\rho=0$, giving opposite strict signs
for $P_\rho$.

Let $P_N,P_M,P_S$ be the constant values on the three axis segments,
in order from top to bottom. On an inner arc centered at height $c$,
the gradient is normal to the arc. Using $\rho' (z)=-(z-c)/\rho$
gives
\[
 \frac{\dd}{\dd z}P(\rho(z),z)
   =(z-c)\bigl(qF'(q)-F(q)\bigr).
\]
Thus the maximum on each inner arc occurs at an endpoint. On the open
outer arc ($\rho>0$) $\rho u_\rho+zu_z=0$, whence
\[
 \frac{\dd}{\dd z}P(\rho(z),z)=-zF(q),\qquad
 \partial_n P=-\frac{\rho^2}{B}\bigl(qF'(q)-F(q)\bigr)<0 .
\]
The equatorial value strictly exceeds both $P_N$ and $P_S$.
Moving inward from the equator increases $P$ further. Since no
interior maximum is possible, the maximum on the closed meridian
must occur on the middle axis segment. In particular
\[
 P_M>\max(P_N,P_S).
\]

\paragraph{Moving the centers.}
Let $X$ be a smooth vector field equal to $e$ near $\overline D_+$
and zero near the other two spheres and outside $B_B$. Transport
$u$ by $x\mapsto x+\tau X(x)$, keeping its values fixed on the
transported points. Changing variables gives the derivative of
$J$ at $\tau=0$ as
\[
 \int_\Omega T:DX\dd x
   =\int_{\partial D_+}e\cdot T n_\Omega\dd S
   =2\pi(P_N-P_M)<0 .
\]
Here $n_\Omega$ points into the hole. On either sphere centered
at height $c$, its $z$ component is $-(z-c)/\delta$, so
$e\cdot T n_\Omega=(z-c)(qF'(q)-F(q))/\delta$. Integrating the
circles with area element $2\pi\delta\dd z$ gives the stated sign.
Taking $X=-e$ near $\overline D_-$ and zero near the other spheres
similarly gives $2\pi(P_S-P_M)<0$. If either radius were less
than $b$, the corresponding transport for small positive $\tau$
would be admissible and lower the energy. Thus $r=t=b$.

\paragraph{Removing the penalty and shrinking the balls.}
The joint minimum at $(b,b)$ is bounded by the cost of the clipped
competitor at $(r_0,t_0)$. Thus its minimizer $u_m$ satisfies
\[
 \int_{B_B}\bigl(|\nabla u_m|^2+2m h(|\nabla u_m|)\bigr)\dd\nu
 \le \E(f).
\]
For fixed $\delta$ take a weak $H^1$ limit along $m\to\infty$.
Convex lower semicontinuity gives energy at most $\E(f)$ and
$\int h(|\nabla u|)\dd\nu=0$. The limit has gradient bounded by
one and hence a $1$-Lipschitz representative on the closed ball
by convexity. It keeps both prescribed values. Now let $\delta$
decrease to zero and take a uniformly convergent and weakly $H^1$
convergent subsequence. The limit $g$ has the desired values and
energy. This order of limits also covers $s=2b$.

\paragraph{The fixed values.}
Independently of the outward motion, the class with values $s,0$
at $be,-be$ is nonempty by clipping the distance to $-be$ at $s$.
After clipping a minimizing sequence to $[0,s]$, compactness and
the fixed-scale lower bound of Theorem~\ref{finiteopt} give
attainment. For minimizers $u,v$ the midpoint is admissible and
\[
 \E((u+v)/2)+\E((u-v)/2)=(\E(u)+\E(v))/2.
\]
Hence $(u-v)/2$ has zero energy. The segment argument of
Theorem~\ref{finiteopt} on any smaller concentric ball forces this
difference to be constant in the open ball, hence also on its closure.
It vanishes at the poles. This proves uniqueness. The comparison
above identifies the fixed-pair minimum with the unrestricted one.
\end{proof}

\paragraph{Scope of verification.}
The formal stress proof uses \texttt{fixedPlateInput} below the diameter.
It constructs the Euler field in the gradient closure, proves
compactness and recovery, and evaluates the first variations. The
boundary regularity, strict angular positivity and regularity for the
stress potential above remain analytic inputs to that proof. The
Gaussian proof in Section~\ref{geometry} requires none of them.

\newpage
\linespread{1.045}\selectfont
\sect{Screening and the global inequality}\label{screen}
We prove Theorem~\ref{law} using the parameters of Section~\ref{application}.
\paragraph{Reduction and screening.}
By \cite[Theorem S17]{Palsson} it suffices for $N\ge1$ to work in
normalized coordinates with finite expected pair energy $V_{ee}$ and
a strictly positive Schwartz marginal density $\eta$ relative to
$\nu$. Write $I=\int\eta^{4/3}\dd\nu$ and
$X=\frac12\iint |x-y|^{-1}\eta(x)\eta(y)\dd\nu(x)\dd\nu(y)-V_{ee}$.
Set $m(y,t)=\int_{B_t(y)}\eta\dd\nu$. Use the scalar curve of
\cite[\S S1.1, (S4)]{Palsson} and its averaging deficit
\begin{align*}
 \mathcal B(v)&=\frac49\int_0^\infty\int
    \big[m(y,t)^2-(m(y,t)-v)_+^2\big]\dd\nu(y)\frac{\dd t}{t^5},\\
 \Delta(v)&=Iv^{2/3}-\mathcal B(v),\qquad
 J=\frac38\int_0^1(v^{-4/3}-1)\Delta(v)\dd v .
\end{align*}
Here $\Delta\ge0$ by \cite[Lemma S2(iii)]{Palsson}. For $0<v<1$ set
$f_0(v)=(v^{-2/3}-1)/2$ and define $r_v$ by $m(y,r_v(y))=v$.
The pooled background $b_0$ in \cite[\S S1.1, p.~12]{Palsson} is the
$f_0(v)\dd v$ average of
$\bar\eta(y,r_v(y))(1-|\nabla r_v(y)|^2)$, with $\bar\eta$ the sphere
mean. By \cite[\S S1.1, (S3)]{Palsson}, at $t_i=|y-x_i|>0$ the residual potential is
$\varphi_i(y)=t_i^{-1}\int_0^1 f_0(v)\mathbf1_{\{m(y,t_i)\le v\}}\dd v$.
Let $A_i$ be the cell where $\varphi_i$ is largest, with ties assigned
to the lowest index. The mean overlap energy is
\[
 L=\mathbb E\sum_i\int_{A_i^c}
 \left(b_0\varphi_i+\tfrac16|\nabla\varphi_i|^2\right)\dd\nu .
\]
Lemma S3 of \cite[(S27)--(S28), p.~22]{Palsson} writes $X$ as the trial cost minus $L$ and a
nonnegative field energy. Proposition S8, (S78), bounds the cost by
$9I/10-J/200$. Thus
\[
 X\le9I/10-J/200-L,\qquad I>0,\qquad J,L\ge0.
\]
We retain both losses. The first controls the reciprocal radius.
The second pays for the excess when several sites contribute at once.

\newpage
\subsection*{Two estimates at one charge}
Let $r(y)$ solve $m(y,r(y))=u$ with $u=z^3$ as in Section~\ref{application}. Since
$0<u<1\le N$, the solution is positive and unique. Lemmas S1 and S4
of \cite{Palsson} give the regularity and integrability in Section~\ref{application},
including $|\nabla r|<1$. Use the same $q,A,E,W$ as in Section~\ref{application}.
Let $K(y)$ count the sites of the random configuration in $B_{r(y)}(y)$.
The marginal identity gives $\mathbb E K(y)=u$. Finite pair energy
excludes collisions almost surely. Since $0.975\le z\le0.993$,
averaging \cite[Lemma S10]{Palsson} and using Tonelli gives
\begin{equation}\label{occ}
 \int q(y)^4\,\mathbb E(K(y)-1)_+\dd\nu(y)\le6L/g^2 .
\end{equation}

\paragraph{Gradient.}
To compare the cost at charge $u$ with the integral defining $J$, use
\[
 V(v)=-2\mathcal B''(v)-\frac{\mathcal B'(v)^2}{\mathcal B(v)},\qquad
 U(x^3)=\frac3{20}x(1-x)^3(8+9x+3x^2),\quad 0<x\le1 .
\]
For clarity, the factor $9/4$ in the gradient bound comes from the
scaled field
\[
 \mathcal Z(v)=\frac23\nabla_y\int_0^\infty
   \min\{m(y,t),v\}\frac{\dd t}{t^2}.
\]
By \cite[Lemma S4]{Palsson},
$\mathcal Z'(u)=(2/3)\nabla q$ and
$\|\mathcal Z'(u)\|_{L^2(\nu)}^2\le V(u)$. Thus $E\le9V(u)/4$.
By \cite[Lemmas S5--S6]{Palsson} the ratio $V(v)/v^{2/3}$ is nonnegative and nonincreasing on $(0,1]$, and
\[
 J\ge\frac38\int_0^1 U(v)V(v)\dd v
   \ge\frac{3V(u)}{8z^2}\int_0^u U(v)v^{2/3}\dd v
   =\frac{3M}{8z^2}V(u).
\]
The last equality follows by substituting $v=x^3$. This proves $E\le GJ$.

\paragraph{Fourth moment.}
The concavity of $\mathcal B^{3/2}$ and its zero trace at the origin
imply that $\Delta(v)/v^{2/3}$ is nondecreasing, as in
\cite[Lemma S9, Step~1]{Palsson}. On $[s,1]$ we have
$\Delta(v)\ge\Delta(s)$ and $3(v^{-4/3}-1)/8\ge(1-v)/2$. Thus
$J\ge(1-s)^2\Delta(s)/4$. Concavity of $\mathcal B$ and the tangent
bound $v^{-1/3}\ge1+(1-v)/3$ give
\[
 \mathcal B'(u)\ge\frac{\mathcal B(s)-\mathcal B(u)}{h_*}
 \ge \frac{2I}{3}\left(1+\frac{1-s}{3}\right)
                -\frac{4J}{h_*(1-s)^2}.
\]
By \cite[Lemma S4]{Palsson},
$4A/9=-2\mathcal B''(u)\ge\mathcal B'(u)^2/\mathcal B(u)$, and
$0<\mathcal B(u)\le z^2 I$. The inequality
$x^2\ge4Ix/3-4I^2/9$ can be used even if the derivative bound is negative.
It gives
\[
 A\ge\frac{3\mathcal B'(u)-I}{z^2}\ge Q_*I-P_*J .
\]
This use of a first derivative follows \cite[\S1]{original}.
The estimates hold without a smallness condition on $J/I$.

\newpage
\linespread{1.045}\selectfont
\subsection*{Transport to the sites}
We use the two radii of \cite{moussan,original}. Write $m_y,M_y$ for
the minimum and maximum of $r$ on $\bB_{b r(y)}(y)$. For each site
$x$ take the maxima
\[
 R_x=\max_y r(y),\qquad S_x=\max_y m_y,\qquad
 d_y\le e,\quad |y-x|\le r(y),
\]
setting both to zero for an empty set. For each eligible $y$,
$\ell r(y)\le m_y\le r(x)\le M_y\le(1+e)r(y)$. Thus $|x-y|\le r(x)/\ell$
locally bounds the centers. The closed graph of eligibility and continuity
of the extrema imply compact fibers and measurable maxima. Indeed,
a set where either maximum is at least a fixed positive number is closed by taking a
converging subsequence of maximizing centers. Also $\ell R_x\le S_x\le R_x$.

Set $D=\sqrt2\,a<1.411$ and $\kappa=2D^3/5$, so that $\ell D>1$ and
$\kappa_0<\kappa<1.13$. Two comparisons will be used.
If $|v-x|<DS_x$, a center attaining $S_x$ has $v$ in its enlarged
ball since $1+D<b$. As $M_y\le m_y+e r(y)\le m_y/\ell$ there,
$S_x\le r(v)\le S_x/\ell$.
For eligible $y$, a center attaining $R_x$ is within
$(1+(1+e)/\ell)r(y)<br(y)$ of $y$. Thus
$R_x-S_x\le M_y-m_y=d_y r(y)$.

For $R_x>0$ put $d=DS_x/R_x>1$, $k=2d^3/5$ and
\[
 \Omega(y,x)=\left(1-\frac{|y-x|^2}{D^2S_x^2}\right)_+,\quad
 \Phi(y,x)=\mathbf1_{\{|y-x|<R_x\}},\quad
 Z=\frac1{\kappa u}\int q(y)^4\,\mathbb E\sum_i\Omega(y,x_i)\dd\nu(y).
\]
Set $k=\Omega=\Phi=0$ when $R_x=0$. The second comparison gives
$k\Phi\ge\kappa w(y)\mathbf1_{\{|y-x|<r(y)\}}$.
To pass from $k\Phi$ to $\Omega$, let $t=|y-x|/R_x$ and use the
field about $x$ with radial component $R_x p(t)/t^2$, where
\[
 p(t)=\int_0^t v^2\big[(1-v^2/d^2)_+-k\mathbf1_{\{v<1\}}\big]\dd v .
\]
Since $p(d)=0$, the field is compactly supported and continuous,
with value zero at $x$ and weak divergence $\Omega-k\Phi$.
For $0<t\le1$, $p(t)/t^2=(1-k)t/3-t^3/(5d^2)$ lies in $[-1/5,1/5]$
since it is bounded below by
$-0.13/3-1/(5\ell^2D^2)$ and above by $(1-\kappa_0\ell^3)/3$.
From $1$ to $d$, $p$
increases to zero. Integration by parts and $R_x\le r(y)/\ell$ on
the support give
\[
 \left|\int q^4(\Omega-k\Phi)\dd\nu\right|
 \le\frac4{5\ell}\int_{B_{DS_x}(x)}q^2|\nabla q|\dd\nu .
\]
A site active at $y$ (meaning $\Omega>0$) satisfies
$\ell r(y)\le S_x\le r(y)$. Every $v\in B_{\ell r(y)}(x)$ counts
$x$ in $K(v)$ by the first comparison. These balls lie in
$B_{(D+\ell)r(y)}(y)$. Integrating $\mathbb E K(v)=u$ there bounds
the expected active count by $u(1+D/\ell)^3$. Sum over sites,
average and apply Tonelli to the error bound. The main term contributes
at least $\kappa u W$ by $\mathbb E K(y)=u$. Thus
\[
 \kappa u Z\ge\kappa u W-
 \frac{4u}{5\ell}(1+D/\ell)^3\int q^2|\nabla q|\dd\nu.
\]
Cauchy--Schwarz and $\kappa>\kappa_0$ give $Z\ge W-T\sqrt{AE}$.

\newpage
\subsection*{Weighted pairs and the conclusion}
Fix $y$ and retain the $n$ active sites of a configuration. For $n\le1$
the sum of their weights is at most one. For $n\ge2$ write
\[
 S_i=S_{x_i},\quad \lambda_i=S_i^{-2},\quad
 c_{ij}=\frac{\lambda_i+\lambda_j}{\sum_k\lambda_k},\quad
 R_{ij}^2=\frac{S_i^2+S_j^2}2,\qquad s_{ij}=\frac{|x_i-x_j|}{2R_{ij}} .
\]
Minimizing $\sum_i\lambda_i|x_i-y|^2$ at the weighted centroid gives
the lower bound $\sum_{i<j}\lambda_i\lambda_j|x_i-x_j|^2/\sum_k\lambda_k$.
Since $\sum_{i<j}c_{ij}=n-1$ and $D^2=2a^2$, this yields
\[
 \sum_i\Omega(y,x_i)-1\le\sum_{i<j}c_{ij}(1-s_{ij}^2/a^2)_+ .
\]

\paragraph{Lens near the observer.}
For $s=s_{ij}<a$ use units $R=R_{ij}$ and let $o$ be the midpoint.
The open unit balls about the sites meet in a lens of $\nu$-volume
$(2+s)(1-s)^2/2$ by integrating two spherical caps. Each point of
the lens is within $\sqrt{1-s^2}$ of $o$, and activity gives
$|y-o|\le\sqrt{D^2-s^2}$ by the parallelogram identity.
For the volume $V$ of the part within $1.42$ of $y$, we claim
\[
 1-s^2/a^2\le C_{\rm lens} V,\qquad C_{\rm lens}=\frac1{a(2+a)(1-a)} .
\]
For $s\le0.71$ move $o$ toward $y$ by $(|o-y|-1.22)_+$.
A ball of radius $0.20$ there fits by $s+|o-y|\le\sqrt2D=2a$ in the shifted
case and $s+0.20<1$ otherwise. Thus the ratio is at most $125<C_{\rm lens}$.
For $0.71\le s\le0.94$ the half facing $y$ fits, since
$3-2s^2<1.42^2$ bounds the squared distance from above.
By symmetry the ratio is at most
$4(1+s)/((2+s)(1-s))\le C_{\rm lens}$.
For $0.94\le s<a$ the whole lens fits since
$\sqrt{2-s^2}+\sqrt{1-s^2}<1.42$. Use
$(1-s)^2\ge4(1-a)(a-s)$ and $(a+s)/(2+s)\le2a/(2+a)$ to bound
\[
 \frac{1-s^2/a^2}{V}=\frac{2(a-s)(a+s)}{a^2(2+s)(1-s)^2}
 \le C_{\rm lens}.
\]

\paragraph{Counting and closure.}
In the original units put $S_*=\max(S_i,S_j)$. Then
$0.96S_*\le R\le S_*\le r(y)$ since $S_i,S_j\in[\ell r(y),r(y)]$.
Each included point $v$ has $S_*\le r(v)\le S_*/\ell$ by the transport estimate above.
Since $R\le S_*<DS_*$, both sites count in $K(v)$, $|v-y|\le1.42r(v)$ and
$q(y)^4R^{-3}\le\ell^{-7}(0.96)^{-3}q(v)^7$.
If $k\ge2$ active sites count at $v$, the sum of $c_{ij}$ over their
pairs is $k-1$ times their fraction of total $\lambda$-weight. Hence
the included pairs have weight at most $(K(v)-1)_+$ in all cases.
The excess for each pair is bounded by $C_{\rm lens}R^{-3}$ times its
included volume. Integrating in $y$ first costs $(1.42r(v))^3$.
After averaging, this gives
\[
 \kappa u Z\le A+\frac{(1.42)^3 C_{\rm lens}}{\ell^7(0.96)^3}
 \int q(v)^4\,\mathbb E(K(v)-1)_+\dd\nu(v).
\]
By \eqref{occ}, $Z\le A/(\kappa_0u)+C_{\rm pair}L$.

Proposition~\ref{conditional} now gives
$X\le(9/10-\delta(F(Q)))I$. The closure theorem used at the start of this appendix
applies with this positive coefficient. Under $x=(3/(4\pi))^{1/3}y$
the measure $\dd\nu(y)$ becomes $\dd x$ and Coulomb energies acquire
the factor $(4\pi/3)^{1/3}$. The density transforms by $\rho(x)=\eta(y)$,
so the power integral is unchanged. This proves \eqref{physical}. An infinite
right side is automatic, and for $N=0$ the marginal vanishes.\hfill$\square$

\newpage
\begingroup\linespread{1.055}
\endgroup
\end{document}